\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.86in,centering,
            headheight=14pt,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[final]{microtype}
\usepackage[hidelinks,bookmarksnumbered,
  pdftitle={Staircase decompositions and Kostant's tensor-square conjecture},
  pdfauthor={Xiangqian Guo and Weizhao Lu},
  pdfsubject={Representation theory of complex semisimple Lie algebras},
  pdfkeywords={Weyl vector, tensor products, Littlewood-Richardson coefficients}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\lev}{\mathfrak{l}}
\newcommand{\un}{\mathfrak{u}^{-}}
\newcommand{\opp}{\mathfrak{p}^{-}}
\newcommand{\col}{\mathbf{c}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\htn}{\operatorname{ht}}
\newcommand{\dom}{\mathrel{\preceq}}
\newcommand{\Qp}{Q^+}
\newcommand{\runin}[1]{\par\par\smallskip\noindent\emph{#1.}\enspace\ignorespaces}
\title[Kostant's tensor-square conjecture]{Staircase decompositions and\\ Kostant's tensor-square conjecture}
\author{Xiangqian Guo}
\author{Weizhao Lu}
\subjclass[2020]{17B10, 05E10}
\keywords{Weyl vector, tensor squares, Littlewood--Richardson coefficients, Horn inequalities}
\date{}

\begin{document}

\begin{abstract}
Let $\rho$ be the half-sum of the positive roots of a complex
semisimple Lie algebra. We give a proof of Kostant's conjecture
that a dominant integral weight $\lambda$ occurs as a highest weight
in $V(\rho)^{\otimes 2}$ if and only if $2\rho-\lambda$ is a
nonnegative integral combination of simple roots.
For the classical series we construct the constituents in arbitrary
rank. The main step decomposes a partition of even size satisfying
a staircase bound into a Littlewood--Richardson target and a sum of
doubled columns. A parabolic quotient joins the blocks of the
construction and supplies a vertical strip in type $B$.
For the five exceptional root systems we give a finite verification
by an integral recurrence derived from the Weyl denominator.
\end{abstract}

\maketitle

\section{Introduction}
Let $\g$ be a finite-dimensional complex semisimple Lie algebra.
Fix a Cartan subalgebra and a set of positive roots $\Phi^+$ with
simple roots $\alpha_i$. Write
\[
 \rho=\tfrac12\sum_{\alpha\in\Phi^+}\alpha,\qquad
 \Qp=\sum_i\Z_{\ge0}\alpha_i.
\]
For a dominant integral weight $a$, denote by $V(a)$ the simple
finite-dimensional module with highest weight $a$. In type $X$ write
$c_X(a,b;z)$ for the multiplicity of $V(z)$ in $V(a)\otimes V(b)$.

The tensor square of $V(\rho)$ has a second interpretation.
As an ungraded $\g$-module, the exterior algebra of the adjoint
representation is a direct sum of $2^{\operatorname{rank}\g}$
copies of this square \cite[Section~5]{Ko}. Indeed, the Weyl
denominator formula gives
$\ch V(\rho)=e^\rho\prod_{\alpha>0}(1+e^{-\alpha})$.
Pairing opposite roots in $\ch\bigwedge\g$ gives the square of this
character, with the extra factor coming from the zero weights.
Kostant's conjecture asks for the support of this decomposition
\cite{BZ,CKM}.

\begin{theorem}[Kostant's conjecture]\label{thm:main}
For every dominant integral weight $\lambda$,
\begin{equation}\label{eq:k}
  \operatorname{Hom}_{\g}\bigl(V(\lambda),V(\rho)^{\otimes2}\bigr)
  \ne0
  \quad\Longleftrightarrow\quad
  2\rho-\lambda\in\Qp .
\end{equation}
\end{theorem}

Every weight of $V(\rho)$ lies in $\rho-\Qp$, which proves necessity.
For a direct sum of simple Lie algebras the order condition is
componentwise and the multiplicities multiply. It remains to prove
the converse in \eqref{eq:k} for each simple type.

\subsection{Prior work}
Berenstein and Zelevinsky proved the type $A$ case
\cite[Theorem~6]{BZ}. Chiriv\`i, Kumar and Maffei proved that
$V(d\lambda)$ occurs in $V(d\rho)^{\otimes2}$ for any saturation
factor $d$ whenever $2\rho-\lambda\in\Qp$. They also reported
computations for the exceptional types
\cite[Theorem~3 and Remark~7]{CKM}.
The saturation statement in \cite[Theorem~1.1]{Spin}, together
with \cite[Theorem~3]{CKM}, would give the type $D$ case.
Our argument uses saturation only for general linear groups.

Di Trani \cite{DT} obtained families of constituents in types
$B$, $C$ and $D$. Boysal \cite[Theorem~1.3]{Boy} proved multiplicity
one at every vertex of the dominant weight polytope of $2\rho$.
For related questions about dilated tensor squares and multiples
of $\rho$ see \cite{BJ,GW}. An application to the Hochschild
cohomology of flag varieties is given in \cite[Theorem~1.3]{Jer}.

\subsection{Outline of the argument}
The difficulty is to obtain the prescribed integral weight before
any dilation. In symplectic and even orthogonal coordinates, $\rho$
is a staircase with one column of each available height. We retain
some columns for a general linear tensor square. Each remaining
column of height $k$ contributes twice a column of height at most
$k$ by an extremal weight construction. The point is to choose
the retained heights so that the residual target occurs in the
general linear square.

Section~\ref{sec:horn} treats pairs of staircases with at most one
repetition each. Section~\ref{sec:join} gives a parabolic lifting
lemma and uses it to join such blocks. Section~\ref{sec:decomp}
proves the main combinatorial result, Proposition~\ref{prop:staircase},
which makes the choice of columns.
Section~\ref{sec:cd} applies it in types $C$ and $D$.
In type $B$ the spin weight accounts for a further vertical strip
by the same lifting lemma (Section~\ref{sec:b}).
Only the exceptional types, treated in Section~\ref{sec:exc},
require a finite computation.

\section{Two staircases with at most one repetition each}\label{sec:horn}
For weakly decreasing integral $m$-tuples write
$c_{\mu,\nu}^{\lambda}$ for the $\GL_m$ tensor multiplicity.
For such lists, $\lambda\dom\gamma$ means equality of total sums
and $\sum_{i=1}^k\lambda_i\le\sum_{i=1}^k\gamma_i$ for $1\le k<m$.
Write $[r]=\{1,\ldots,r\}$, with $[0]=\varnothing$.

We recall the precise form of the Horn inequalities we need
\cite[Theorems~11 and 12]{Fulton}, including type $A$ saturation
\cite{KT}. For $S=\{s_1<\cdots<s_h\}\subseteq[m]$ put
$\tau(S)=(s_h-h,\ldots,s_1-1)$. Then $c_{\mu,\nu}^{\lambda}>0$
is equivalent to trace equality and
\begin{equation}\label{eq:horn}
 \sum_{i\in K}\lambda_i\le
 \sum_{i\in I}\mu_i+\sum_{i\in J}\nu_i
\end{equation}
for all $1\le h<m$ and all $h$-element $I,J,K\subseteq[m]$ with
$c_{\tau(I),\tau(J)}^{\tau(K)}>0$. Equivalently, there are Hermitian
matrices with spectra $\mu,\nu$ and sum spectrum $\lambda$.
The formulation for integral lists follows from the one for partitions
by adding constants to the inputs and their sum to the output.
On representations these are determinant twists.

We will also use a direct consequence. If several triples have
positive multiplicities, form three lists by concatenating the
respective inputs and outputs and sorting \emph{each list separately}
in decreasing order. The new triple has positive multiplicity by
taking direct sums of the respective Hermitian matrices and applying
the same equivalence.

\begin{lemma}\label{lem:flat}
Let $m,r,s,L,M$ be integers with $m\ge1$ and $0\le r,s\le m$. Define
\[
  \mu_i=L-(i-1)-\one_{\{i\le r\}},\qquad
  \nu_i=M-(i-1)-\one_{\{i\le s\}}\qquad(1\le i\le m).
\]
For every weakly decreasing integral list $\lambda$ of length $m$,
\[
  c_{\mu,\nu}^{\lambda}>0
  \quad\Longleftrightarrow\quad \lambda\dom\mu+\nu .
\]
\end{lemma}
\begin{proof}
Necessity is the highest-weight bound. Suppose $\lambda\dom\mu+\nu$.
Put $T_j=j(j-1)/2$ and $x_i=L+M-\lambda_i-(i-1)$. Dominance and
the order of the entries of $\lambda$ give
\begin{equation}\label{eq:prefix}
  x_{i+1}\ge x_i-1,\qquad
  \sum_{i=1}^j x_i\ge T_j+\min(j,r)+\min(j,s).
\end{equation}

\par\smallskip\noindent\emph{Reduction of the Horn inequalities.}
For $K=\{k_1<\cdots<k_h\}$ define
\[
 c(K)=\#\{u:k_u\le r+s-h\},\qquad
 H(K)=\min\{r+s,h+c(K),h+r,h+s\}.
\]
Consider a triple in \eqref{eq:horn}. Set $a=\#(I\cap[r])$,
$b=\#(J\cap[s])$. For any $h$-element set $S$ we have
$\sum_{i\in S}(i-1)=T_h+|\tau(S)|$, where $|\tau|$ denotes size.
Since $|\tau(K)|=|\tau(I)|+|\tau(J)|$, substitution in
\eqref{eq:horn} reduces it to $\sum_{i\in K}x_i\ge T_h+a+b$.

We claim that $a+b\le H(K)$. The bounds $r+s,h+r,h+s$ are immediate.
It remains to check $a+b\le h+c(K)$, and we may assume $a+b>h$.
Write $I=\{i_1<\cdots<i_h\}$ and $J=\{j_1<\cdots<j_h\}$.
For $p=h-a+1$, $q=h-b+1$ we have $1\le p,q$ and $p+q-1\le h$.
The given smaller coefficient supplies a Hermitian sum with spectra
$\tau(I),\tau(J),\tau(K)$. Weyl's eigenvalue inequality gives
\begin{align*}
 k_{a+b-h}-(a+b-h)
  &=\tau(K)_{p+q-1}\\
  &\le \tau(I)_p+\tau(J)_q
   =(i_a-a)+(j_b-b)\le r+s-a-b .
\end{align*}
Thus $k_{a+b-h}\le r+s-h$, proving the claim.

\par\smallskip\noindent\emph{A bound for arbitrary subsets.}
It now suffices to prove
\begin{equation}\label{eq:subset}
 \sum_{i\in K}x_i\ge T_h+H(K)\qquad (K\subseteq[m],\ h=\#K).
\end{equation}
Suppose $K$ is a counterexample of least cardinality. The empty
set satisfies \eqref{eq:subset}, so $h\ge1$. Write $c=c(K)$,
$k=k_h$, $d_0=0$ and $d_u=k_u-u$ for $1\le u\le h$. Then
$0=d_0\le d_1\le\cdots\le d_h=k-h$.

For $K'=K\setminus\{k_u\}$ the threshold in $c(K')$ increases
by one, so $c(K')\ge c-\one_{\{u\le c\}}$.
Each of the four quantities in the minimum defining $H$ drops by
at most $1+\one_{\{u\le c\}}$. By integrality,
$\sum_{i\in K}x_i\le T_h+H(K)-1$. Subtracting the valid bound for
$K'$ and using $T_h-T_{h-1}=h-1$ gives
\begin{equation}\label{eq:entry}
 x_{k_u}\le h-2+H(K)-H(K')\le h-1+\one_{\{u\le c\}}.
\end{equation}

Write the omitted indices of $[k]$ as $j_1<\cdots<j_{k-h}$.
For each $j_t$, let $k_u$ be the first selected index larger than
$j_t$. Then $j_t=t+u-1$, so $k_u-j_t=d_u+1-t$. If $u\le c$,
then $t\le d_u\le d_c$. Using \eqref{eq:prefix} backwards from
$k_u$ and then \eqref{eq:entry}, we obtain
\[
 x_{j_t}\le x_{k_u}+k_u-j_t
 \le h+d_u-t+\one_{\{u\le c\}}
 \le k-t+\one_{\{t\le d_c\}} .
\]
Summing gives $\sum_t x_{j_t}\le T_k-T_h+d_c$.
Subtract this from the prefix estimate at $k$ to get
\[
 \sum_{i\in K} x_i\ge T_h+\min(k,r)+\min(k,s)-d_c.
\]
If $k\le\min(r,s)$, then $2k-d_c\ge k+h\ge h+c$.
If $\min(r,s)\le k\le\max(r,s)$, then
$k+\min(r,s)-d_c\ge h+\min(r,s)$.
If $k>\max(r,s)$ and $c=0$, then $d_c=0$.
In the remaining case $d_c=k_c-c\le r+s-h-c$, giving
$r+s-d_c\ge h+c$. Each case proves \eqref{eq:subset}, a contradiction.
This proves all the Horn inequalities. Trace equality was assumed.
\end{proof}

\begin{corollary}\label{cor:a}
Theorem~\ref{thm:main} holds in type $A_{m-1}$ for $m\ge2$.
\end{corollary}
\begin{proof}
Lift $\rho$ to $\gamma=(m-1,\ldots,0)$ for $\GL_m$. Write
$2\rho-\lambda=\sum_{i<m}d_i\alpha_i$ with $d_i\in\Z_{\ge0}$.
The lift $2\gamma-\sum_{i<m}d_i(e_i-e_{i+1})$ is weakly decreasing
because its consecutive differences are the Dynkin labels of $\lambda$.
It has the same sum as $2\gamma$ and prefix deficits $d_i$.
Apply Lemma~\ref{lem:flat} with $r=s=0$, $L=M=m-1$, and restrict
to $\mathfrak{sl}_m$.
\end{proof}

\section{A parabolic quotient and a rule for joining blocks}\label{sec:join}
We first prove a representation-theoretic observation used here
and in type $B$. Let $\g$ be semisimple or $\mathfrak{gl}_r$, and
let $\opp=\lev\oplus\un$ be an opposite standard parabolic with its
\emph{full} Levi subalgebra. Thus $\un$ consists of the negative
root spaces outside $\lev$. Both $\lev$ and $\g$ contain the same
Cartan subalgebra. Write $W(a)$ for the simple $\lev$-module of
highest weight $a$, including its central character. Whenever it is
viewed as a module for $\opp$, $\un$ acts by zero. All modules here
are finite-dimensional weight modules over $\C$.

\begin{lemma}[Parabolic lifting]\label{lem:lift}
Let $a,b,s,t,\theta,z$ be dominant integral weights for $\g$,
and $\zeta$ a dominant integral weight for $\lev$. Assume $s$ and $t$ pair
to zero with every simple coroot of $\lev$. Suppose
\[
 \begin{aligned}
 W(\zeta)&\subset W(a)\otimes W(b),\\
 V(\theta)&\subset V(s)\otimes V(t),\\
 W(z)&\subset W(\zeta)\otimes W(\theta).
 \end{aligned}
\]
Then $V(z)\subset V(a+s)\otimes V(b+t)$.
\end{lemma}
\begin{proof}
For any dominant $\gamma$, the quotient by the action of $\un$ is
\begin{equation}\label{eq:coinv}
 V(\gamma)_{\un}
 := V(\gamma)/\un V(\gamma) \simeq W(\gamma).
\end{equation}
Indeed, the Levi submodule generated by a highest vector is simple
of highest weight $\gamma$. Order the negative root vectors with
those in $\un$ to the left of those in $\lev$.
The Poincar\'e--Birkhoff--Witt theorem gives
$V(\gamma)=U(\un)W(\gamma)$.
Take the element of the Cartan subalgebra on which simple roots
of the Levi have value zero and all omitted simple roots have
value one. Each factor from $\un$ strictly lowers its eigenvalue,
whereas $W(\gamma)$ lies in the top eigenspace. This proves
\eqref{eq:coinv}. In particular, for a completely reducible
$\g$-module $Y$, a surjection $Y\twoheadrightarrow W(z)$ of
$\opp$-modules implies $V(z)\subset Y$. Such a map factors through
$Y_{\un}$, and $W(\gamma)\simeq W(z)$ forces $\gamma=z$ because
the full Cartan subalgebra is retained.

Let $\pi_a$ be the quotient map in \eqref{eq:coinv}. Restrict
$\pi_a\otimes 1$ to the simple submodule generated by the product
of highest vectors. This gives a map of $\opp$-modules
\begin{equation}\label{eq:projection}
 V(a+s)\ \longrightarrow\ W(a)\otimes V(s).
\end{equation}
The image contains $\bar v_a\otimes v_s$, where $\bar v_a$ and
$v_s$ are nonzero highest vectors. The assumption on $s$ makes
$W(s)$ one-dimensional, so $U(\un)v_s=V(s)$. Since $\un$
acts trivially on $W(a)$, the image contains
$\bar v_a\otimes V(s)$. For $X\in\lev$,
\[
 Xw\otimes v=X(w\otimes v)-w\otimes Xv .
\]
Consequently the set of $w\in W(a)$ for which $w\otimes V(s)$
is in the image is a nonzero $\lev$-submodule. It equals $W(a)$,
proving surjectivity of \eqref{eq:projection}.

Tensor this surjection with the one for $b,t$ and permute the
factors. We obtain successive surjections of $\opp$-modules
\[
\begin{aligned}
 V(a+s)\otimes V(b+t)
 &\twoheadrightarrow W(a)\otimes W(b)\otimes V(s)\otimes V(t)\\
 &\twoheadrightarrow W(\zeta)\otimes V(\theta)\\
 &\twoheadrightarrow W(\zeta)\otimes W(\theta)
 \twoheadrightarrow W(z).
\end{aligned}
\]
For the second arrow use the first two hypotheses and complete
reducibility. The next arrow uses \eqref{eq:coinv}, and the last
uses the third hypothesis. The purely Levi projections here are between
modules on which $\un$ acts trivially. Applying \eqref{eq:coinv}
to the source proves the assertion.
\end{proof}

\subsection{Joining blocks}
We now read lists of length $r$ in \emph{weakly increasing} order.
In this subsection a list labeling a representation is reversed
when interpreted as a highest weight in the usual convention.
Thus a column is an indicator of a final segment, and a positive
root moves a unit from a smaller index to a larger one. Write
$\varepsilon_i$ for the $i$th coordinate vector in this order.

For lists $v,z$ of length $r$ we measure the difference between
$z$ and $2v$ by the prefix sums
\[
 D_0=0,\qquad D_j=\sum_{i=1}^j(z_i-2v_i).
\]
\begin{lemma}[Joining blocks]\label{lem:join}
Let $v,z$ be weakly increasing integral lists with
$D_r=0$ and $D_j>0$ for $0<j<r$.
Divide the lists into nonempty consecutive blocks. Inside each
block the successive differences of $v$ are one, except for at
most one zero per block. At every boundary after position $j$
assume $D_j=1$ and $v_{j+1}>v_j$. Then $V(z)\subset V(v)^{\otimes2}$
for $\mathfrak{gl}_r$.
\end{lemma}

\begin{proof}
In a single block this is Lemma~\ref{lem:flat}. Indeed, for a reversed block of length $m$
with a tie at positions $j,j+1$, adding one to its first $j$
entries gives a staircase with all gaps one. The case without
a tie uses $j=0$. With two or more blocks use the corresponding
block Levi. Let $B_-$ and $B_+$ be the first and last blocks, and put
$p=\max B_-$, $q=\min B_+$. Define two columns
\[
 s=\one_{B_+},\qquad t=\one_{[r]\setminus B_-}.
\]
They are constant within each block. The lists $a=v-s$
and $b=v-t$ are weakly increasing since $v$ jumps by at least
one at the cuts. This also works for two blocks, when $s=t$.

Put $\widehat z=z-\varepsilon_1+\varepsilon_r$.
The sum of $z-2v$ on a block is $1$, $0$ or $-1$ according as the
block is first, intermediate or last. Hence $\widehat z$ and $2v$
have equal block sums. Within each block, the sum of
$\widehat z-2v$ over a proper nonempty initial segment ending at
global position $j$ is $D_j-1\ge0$. For the first block this
subtracts the unit at position one. For every later block it
subtracts the incoming slack. The modified lists are still ordered
within each block. Lemma~\ref{lem:flat}, followed by determinant
twists on each block, therefore gives
\[
 W(\widehat z-s-t)\subset W(v-s)\otimes W(v-t).
\]

Now put $\theta=s+t+\varepsilon_p-\varepsilon_q$.
This list is weakly increasing. It has a final one on $B_-$
after any zeros, ones on intermediate blocks, and an initial one
on $B_+$ before any twos. The difference $\theta-s$ is a zero-one
list with $|t|$ ones, so the vertical Pieri rule
\cite[(16)]{Fulton} gives $V(\theta)\subset V(s)\otimes V(t)$.
If $E_-,E_+$ are the standard modules of the extreme blocks, then
\[
 W(\widehat z-s-t)\otimes W(\theta)
 \simeq W(\widehat z)\otimes E_-\otimes E_+^* .
\]
Indeed $\varepsilon_p$ is the standard highest weight in the first
block and $-\varepsilon_q$ the dual standard highest weight in the last.
One-box Pieri adds back the box at position $1$ and its dual removes
the box at position $r$. Both operations are allowed since the desired
lists are ordered in the respective blocks. This gives $W(z)$ in the
last display. Lemma~\ref{lem:lift} now gives $V(z)$ in $V(v)^{\otimes2}$.
\end{proof}

\section{Decomposing a partition under a staircase bound}\label{sec:decomp}
Fix $n\ge1$. A partition is written in the usual weakly decreasing
order, padded with zeros to length $n$. Put
\[
 \col_j=(1^j,0^{n-j})\quad(0\le j\le n),\qquad
 \delta_m=\sum_{j=1}^m\col_j=(m,m-1,\ldots,m-n+1),
 \qquad m\in\{n-1,n\}.
\]
In particular $\col_0=0$. The task is to keep some columns of
$\delta_m$ for a general linear tensor product. Each unused height
$k$ will supply a doubled column of some height $h_k\le k$.

\begin{proposition}[Staircase decomposition]\label{prop:staircase}
Let $\lambda$ be a partition of even size with at most $n$ rows and
\begin{equation}\label{eq:bound}
 \sum_{i=1}^j\lambda_i\le j(2m+1-j)\qquad (1\le j\le n).
\end{equation}
There exist $S\subseteq[m]$ and integers $0\le h_k\le k$ for
$k\in[m]\setminus S$ such that, for
\[
 \nu=\sum_{k\in S}\col_k,\qquad
 \eta=\sum_{k\in[m]\setminus S}\col_{h_k},\qquad
 \xi=\lambda-2\eta ,
\]
the list $\xi$ is a partition and $c_{\nu,\nu}^{\xi}>0$.
\end{proposition}

The proof has two steps. First we work in the original row positions.
We construct short staircases and keep track of how their sums differ
from the corresponding target sums. Then we replace each distinct
input value by its rank starting at zero. This ensures that the
retained columns have distinct heights. The essential point in the
second step is that the adjusted target is still ordered.

\subsection{Construction before sorting}
Read the rows in increasing order. Thus $a_i=\lambda_{n+1-i}$ and
$b_i=m-n+i$. For integers $u_i$ to be assigned, write
\[
 P_0=0,\qquad P_j=\sum_{i=1}^j(a_i-2u_i).
\]
A stage consists of a nonempty interval of successive rows. In each
stage a subsequence, beginning at the first row, will form one block.
All other rows of the stage will be treated as separate singletons.

\begin{lemma}\label{lem:raw}
Under the hypotheses of Proposition~\ref{prop:staircase}, the rows
can be divided into stages and assigned integers $0\le u_i\le b_i$
with the following properties.
\begin{enumerate}
\item On the block of each stage the successive differences of $u$
are one except for at most one zero. Its first value $q$ is
nondecreasing from stage to stage.
Every separate singleton in that stage satisfies $a_i=2u_i$,
and its value $u_i$ lies between the first and last block values.
\item All $P_j$ are nonnegative and $P_n=0$. Each stage ends with
slack zero or one. After each proper nonempty prefix of its block,
the slack, computed from the beginning of the whole list, is
strictly positive.
\item When a stage ends with slack one, the first value of the next
block is strictly greater than the last value of this block.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Starting a stage.}
Reindex the unprocessed suffix of both $a$ and $b$ locally
from $1$ to $\ell$. Thus $b_i=b_1+i-1$ locally, with $b_\ell=m$.
Let $p$ be the slack at the end of the preceding stage, initially
zero. We maintain $p\in\{0,1\}$. Define
\begin{equation}\label{eq:choice}
 \begin{aligned}
 A_j&=p+\sum_{i=1}^j a_i,\qquad
 q=\min\left\{ b_1,\ \min_{1\le j\le \ell}
                 \left\lfloor \frac{A_j}{2j}\right\rfloor\right\},\\
 F_j&=A_j-2qj-j(j-1).
 \end{aligned}
\end{equation}
Here $F_j$ is the slack for the tentative list $q,q+1,\ldots$.
We have $0\le q\le b_1$ and $A_j\ge 2qj$. Moreover $A_\ell$ equals
$|\lambda|$ minus twice the sum of the already assigned values, so
it is even. Since these $\ell$ rows are the $\ell$ largest of the original
partition, \eqref{eq:bound} gives
\[
 A_\ell\le 1+\ell(2m+1-\ell)=1+2\sum_{i=1}^\ell b_i.
\]
By parity $A_\ell\le 2\sum_{i=1}^\ell b_i$.

\par\smallskip\noindent\emph{Choosing the provisional block.}
Take the first $k$ with $F_k\le1$. Such a $k$ exists. If $q=b_1$,
then $F_\ell\le0$. Otherwise some $j$ attains the minimum of the
floors, so $F_j<2j-j(j-1)\le2$.
For $k=1$ we have $0\le F_k\le1$. If $k\ge2$, minimality of $k$
and monotonicity of $a$ give
\[
 2\le F_{k-1}\le p+(k-1)(a_k-2q-k+2).
\]
The last parenthesis is an integer and $p\le1$. Thus
\begin{equation}\label{eq:kbound}
 a_k\ge 2q+k-1,\qquad
 F_k=F_{k-1}+a_k-2(q+k-1)\ge3-k \quad(k\ge2).
\end{equation}
Choose $d\in\{0,1\}$ congruent to $F_k$ modulo two and put
$f=(d-F_k)/2$. We have $0\le f<k$, since $f=0$ for $k=1$ and
$2f\le k-2$ otherwise. For a block of length $h$ use the notation
\begin{equation}\label{eq:block}
 U_i(h,g)=q+i-1-\one_{\{i>h-g\}}
       \qquad(1\le i\le h,\ 0\le g<h).
\end{equation}
Set $u_i=U_i(k,f)$ for the provisional block $1\le i\le k$ using \eqref{eq:block}.
This block starts at $q$, fits the bounds $b_i$, and has at most one
repeated entry. Lowering the last $f$ entries by one increases
the terminal slack by $2f$ to $d$. At each proper nonempty prefix
the slack is at least $F_j\ge2$. Write $v=U_k(k,f)$.

\par\smallskip\noindent\emph{An outgoing slack of zero or one.}
If $d=0$, retain the block and end the stage. If $d=1$, the
unprocessed entries after position $k$ have odd sum because $A_\ell$
is even. Starting just after $k$, set aside the longest initial
run of even entries at most $2v$. Assign $u_i=a_i/2$ on these
separate singletons. They change no slack and satisfy
$q\le u_i\le v\le b_i$. For the lower bound use \eqref{eq:kbound}
when $k\ge2$, and $a_1=2q+1-p\ge2q$ when $k=1$.
There must be a next entry $x$, since an odd entry remains.

If $x\ge2v+2$, end the stage immediately before $x$ with slack one.
The next cap is at least $v+1$, and all remaining entries are at
least $2(v+1)$. Thus \eqref{eq:choice} gives $q'\ge v+1$ at the
next stage, proving the strict jump required in part~3.

\par\smallskip\noindent\emph{Extending the block.}
In the other case $x$ is odd and $x\le2v+1$. Add only the row of
$x$ to the block, leaving the intervening singletons in place.
On these $k+1$ block rows, in order, replace the provisional
values by $U_i(k+1,f')$, where
\[
 F'=F_k+x-2(q+k),\qquad f'=-F'/2 .
\]
Here $F'$ is the trial slack with no entries lowered. It is even,
and $F'\le0$ since $F_k\le1$ and $x\le2(q+k)-1$. If $k\ge2$,
\eqref{eq:kbound} and $x\ge a_k$ give
\[
 F'\ge (3-k)+(2q+k-1)-2(q+k)=2-2k .
\]
If $k=1$, the odd integer $x$ lies between $2q$ and $2q+1$,
so $x=2q+1$ and $F'=0$. Thus $0\le f'<k+1$ in all cases.
The new block starts at $q$, has terminal slack zero and fits
the caps. Indeed the row of $x$ has local position at least $k+1$.
Its assigned value $w=U_{k+1}(k+1,f')$ is at least $q+k-1\ge v$,
so the separate singletons still lie in the block's range.

The first $k-1$ prefix slacks are at least the corresponding $F_j$.
The slack just before the row of $x$ is $2w-x$, since the new
terminal slack is zero. If $x\le2(q+k)-3$, this is at least one.
The only other possibility is $x=2(q+k)-1$. Then $v=q+k-1$,
so $f=0$, $F_k=1$, $F'=0$ and $w=q+k$. Again $2w-x=1$.
This also controls the slack at every intervening singleton.
End the stage after $x$ with slack zero.

\par\smallskip\noindent\emph{Termination and monotonicity.}
Every stage processes at least one row. The final slack is zero,
since it belongs to $\{0,1\}$ and has the parity of $|\lambda|$.
It remains to check the first values $q$. If another row exists
in the suffix at the start of this stage, then $a_2\ge2q$.
Indeed $a_1\ge2q-p$, and the only delicate case is $p=1$ and
$a_1=2q-1$, when $A_2\ge4q$ forces $a_2\ge2q$. Thus every row
left for the next stage is at least $2q$. The cap increases and
the incoming slack is nonnegative, so the next $q'$ is at least $q$.
\end{proof}

\subsection{Sorting and removing repeated columns}
\begin{proof}[Proof of Proposition~\ref{prop:staircase}]
Use the stages of Lemma~\ref{lem:raw}, again with global indices.
Let $T$ be the \emph{set} of distinct values of $u$. For $t\in T$ put
\[
 R(t)=\#\{s\in T:s<t\},\qquad E(t)=t-R(t).
\]
List $T$ as $t_0<t_1<\cdots<t_N$. Then $R(t_j)=j$ and
$E(t_j)=t_j-j\ge0$. Both functions are nondecreasing on $T$, and
$E$ is constant on each interval of consecutive integers in $T$.
Define
\begin{equation}\label{eq:adjust}
 w_i=R(u_i),\qquad e_i=E(u_i),\qquad z_i=a_i-2e_i .
\end{equation}
In a given stage the block attains every integer from its first
value to its last, and every separate singleton lies in this interval.
Thus $e_i$ is constant throughout a stage. Its value is $E(q)$ there,
so the offsets are weakly increasing in the original row order by
the monotonicity of the stage minima.

We claim that $z$ is weakly increasing and nonnegative.
When $e_{i+1}=e_i$, this follows for the pair from $a_i\le a_{i+1}$.
At a strict increase we are at a stage boundary, so $P_i\le1$.
Also $u_{i+1}>u_i$ by monotonicity of $E$, hence $w_{i+1}-w_i\ge1$.
Since $z_i-2w_i=a_i-2u_i=P_i-P_{i-1}$, we have
\begin{align*}
 z_1&=2w_1+P_1\ge0,\\
 z_{i+1}-z_i
 &=2(w_{i+1}-w_i)+P_{i+1}+P_{i-1}-2P_i
 \ \ge\ 2-2P_i\ \ge\ 0
\end{align*}
at such a boundary. This proves the claim.

Discard the separate singletons temporarily. Join each block to
the next one when its stage ends with slack one. End a group of
blocks whenever the outgoing slack is zero. Within a group the two
lists $w,z$ are weakly increasing. Indeed, on a block $w$ is obtained
from $u$ by a constant shift, and at a join $R$ preserves the strict
increase. Each group starts and ends at slack zero. Its internal
slacks are positive, and the slack at each join is one, because
\eqref{eq:adjust} preserves every slack and discarded singletons
have $z_i=2w_i$. Thus Lemma~\ref{lem:join} applies to every group.
Each singleton contributes the corresponding one-dimensional
tensor product. Taking direct sums of Hermitian matrices as in
Section~\ref{sec:horn} gives
\[
 c_{\nu,\nu}^{\xi}>0,\qquad
 \nu=\operatorname{sort}_{\downarrow}(w),\qquad
 \xi=(z_n,\ldots,z_1).
\]

Put $\eta=(e_n,\ldots,e_1)$. Both $\xi$ and $\eta$ are partitions,
and $\lambda=\xi+2\eta$. Sorting $u$ in decreasing order sorts
$R(u)$ and $E(u)$ in decreasing order simultaneously, so
$\operatorname{sort}_{\downarrow}(u)=\nu+\eta$. The first $j$
original entries of $u$ are at most $b_j$. Consequently the
$j$th smallest value, counting repetitions, is at most $b_j$, or
equivalently
\begin{equation}\label{eq:contain}
 \nu_i+\eta_i\le m+1-i\qquad (1\le i\le n).
\end{equation}
The entries of $\nu$ range over all integers from $0$ to $N$.
Taking $\nu_{n+1}=0$, we have $\nu_i-\nu_{i+1}\in\{0,1\}$ and
$\nu_n=0$. Hence $\nu=\sum_{k\in S}\col_k$ for a set of distinct
heights $S\subseteq[n-1]\subseteq[m]$. Subtracting $\nu_i$ from
\eqref{eq:contain} gives
\[
 \eta_i\le\#\{k\in[m]\setminus S:k\ge i\}.
\]
Here $\eta_i$ counts the columns of $\eta$ of height at least $i$.
In particular there are enough unused heights by taking $i=1$.
Match the two lists of heights in decreasing order, padding the
columns of $\eta$ with zeros. If the $j$th column of $\eta$
had height $i$ larger than its match, there would be at least
$j$ such columns of height at least $i$ but fewer than $j$
available heights that large. The displayed bound excludes this.
Thus each matched height $h_k$ is at most $k$, as required.
\end{proof}

\begin{example}[A separate singleton]\label{ex:skip}
Take $n=4$, $m=3$, $\lambda=(3,2,2,1)$.
The lists $a=(1,2,2,3)$ and $b=(0,1,2,3)$ give a first block
with input $(0)$ and outgoing slack one. In the next stage
$p=q=1$ and $k=1$. The first $2$ is in the provisional block.
The second $2$ is set aside, and the block is extended by the
row of $3$. Thus its input is $(1,2)$ on global rows $2,4$.
The joined group has input $(0\mid1,2)$ and target $(1\mid2,3)$.
The separate row has input $1$ and target $2$. The combined
coefficient has $\nu=(2,1,1,0)$ and $\xi=\lambda$, with $h_2=0$.
\end{example}

\section{Symplectic and even orthogonal types}\label{sec:cd}
We use two basic facts about tensor products. For the first we give
the short proof of the special case needed here.

\runin{Extremal components}
If $a,b$ are dominant integral, $w$ is a Weyl group element and
$\gamma=a+wb$ is dominant, then $c_X(a,b;\gamma)=1$.
This is the dominant-sum case of the PRV theorem \cite{PRV}.
Indeed put $A_\mu=\sum_{u\in\mathcal W}\det(u)e^{u\mu}$ for the Weyl group $\mathcal W$.
By the Weyl character formula the coefficient of $e^{\gamma+\rho}$
in $A_{a+\rho}\ch V(b)$ equals the desired multiplicity. The identity
term contributes the multiplicity of $wb$, which is one.
For $u\ne1$, using a Weyl-invariant Euclidean norm, we have
\[
 \|\gamma+\rho-u(a+\rho)\|^2-\|b\|^2
 =2\bigl(\gamma+\rho,\,a+\rho-u(a+\rho)\bigr)>0 .
\]
The difference in the second argument is a nonzero sum of positive
roots, and $\gamma+\rho$ is strictly dominant. Every weight of
$V(b)$ has norm at most $\|b\|$. In fact, its dominant conjugate
$\beta$ is a weight and $(b-\beta,b+\beta)\ge0$ since
$b-\beta\in\Qp$. This excludes all other terms.

\runin{Addition of positive triples}
If $c_X(a,b;z)$ and $c_X(a',b';z')$ are positive, then so is
$c_X(a+a',b+b';z+z')$. To see this, let $G$ be the simply connected
semisimple group and put $z^*=-w_0z$ for the dual label.
A nonzero invariant linear form $\ell$ on
$V(a)\otimes V(b)\otimes V(z^*)$ gives a regular function on $G^3$
by evaluation on
$g_1v_a\otimes g_2v_b\otimes g_3v_{z^*}$, with $v$ denoting
highest vectors. It is nonzero because each orbit spans its module.
The product with the analogous function for the second triple
is nonzero by irreducibility of $G^3$. In each pair the tensor of
highest vectors generates the module of the sum of the labels.
Thus the product is obtained from a nonzero invariant form on
the three such modules. Since $z^*+z'^*=(z+z')^*$, this proves
the assertion.

\begin{lemma}\label{lem:columns}
Suppose the decomposition in Proposition~\ref{prop:staircase} holds for
$\lambda$. Then $c_{C_n}(\delta_m,\delta_m;\lambda)>0$.
The same holds in $D_n$ for $m=n-1$ and $n\ge4$.
\end{lemma}
\begin{proof}
In standard orthonormal coordinates the roots $e_i-e_j$ together
with the full Cartan subalgebra define a Levi $\mathfrak{gl}_n$.
All positive roots outside this Levi increase the sum of coordinates.
Thus the top Levi submodule of $V(\nu)$, of highest weight $\nu$,
is killed by their root spaces. A Levi highest vector of weight $\xi$
in the square of this submodule is consequently highest for the
whole algebra. This proves $c_X(\nu,\nu;\xi)>0$.

For an unused $k$, flip the signs of the last $k-h_k$ ones in
$\col_k$. In $C_n$ all sign changes are allowed. In $D_n$ we
have $k\le n-1$, so we can also change the sign at a zero entry
if necessary to obtain an even number of sign changes.
The sum of $\col_k$ and this extremal weight is $2\col_{h_k}$,
which is dominant. Adding the resulting triples gives
input $\nu+\sum_{k\notin S}\col_k=\delta_m$ in both factors
and output $\xi+2\eta=\lambda$. Here and below unused indices
are taken in $[m]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} in types $C$ and $D$]
Let $s_j=\sum_{i=1}^j(2\rho_i-\lambda_i)$.
In $C_n$, $\rho=\delta_n$ and the simple roots are
$e_i-e_{i+1}$ for $i<n$ and $2e_n$. Dominant integral weights
are partitions. The coefficients of $2\rho-\lambda$ in this basis
are $s_1,\ldots,s_{n-1},s_n/2$. Thus the root-order condition is precisely
\eqref{eq:bound} with $m=n$ and even $|\lambda|$.

In $D_n$, $n\ge4$, we have $\rho=\delta_{n-1}$.
The hypothesis $2\rho-\lambda\in\Qp$ forces integral coordinates
and even total, since $2\rho$ and all roots have these properties.
The diagram automorphism changing the sign of the last coordinate
fixes $\rho$ and preserves the order and the multiplicity. Assume
therefore $\lambda_n\ge0$, so that $\lambda_1\ge\cdots\ge
\lambda_{n-1}\ge|\lambda_n|$ makes $\lambda$ a partition.
With final simple roots $e_{n-1}-e_n$ and $e_{n-1}+e_n$, the
coefficients in the simple root basis are
\[
 s_1,\ldots,s_{n-2},\qquad s_n/2+\lambda_n,\qquad s_n/2 .
\]
Since $s_{n-1}=s_n+\lambda_n$, nonnegativity is equivalent to
$s_j\ge0$ for every $j$. This gives \eqref{eq:bound} with $m=n-1$.
In both cases apply Proposition~\ref{prop:staircase} and
Lemma~\ref{lem:columns}.
\end{proof}

\begin{example}\label{ex:c}
Consider $\lambda=(11,9,9,3,3,3)$ in type $C_6$. Its third row
exceeds the third entry of $2\delta_6$, but all the prefix bounds hold.
The following table gives the stages in the proof of
Proposition~\ref{prop:staircase}. The columns $k,d$ refer
to the provisional block. The first and third stages each extend it by
one odd entry.
\begin{center}
\begin{tabular}{@{}clrrrrcr@{}}
\toprule
Stage & Rows of $a$ & $p$ & $q$ & $k$ & $d$ & Final $u$ & Offset\\
\midrule
1 & $3,3$    & 0 & 1 & 1 & 1 & $(1,2)$   & 1\\
2 & $3$      & 0 & 1 & 1 & 1 & $(1)$     & 1\\
3 & $9,9,11$ & 1 & 4 & 2 & 1 & $(4,5,6)$ & 2\\
\bottomrule
\end{tabular}
\end{center}
The second stage ends with slack one, so it joins the third.
After adjustment the two groups have input and target lists
\[
 ((0,1),(1,1)),\qquad
 ((0\mid 2,3,4),(1\mid5,5,7)).
\]
The bar denotes the join. The slacks in the second group are
$1,2,1,0$. Lemma~\ref{lem:join} uses the modified targets
$(0)$ and $(5,5,8)$ for its two blocks. Sorting the combined input
and reversing the target gives
\[
 \nu=(4,3,2,1,0,0),\qquad \xi=(7,5,5,1,1,1).
\]
Hence $S=\{1,2,3,4\}$. The reversed offsets form
$\eta=(2,2,2,1,1,1)=\col_6+\col_3$, so the two unused heights
$6,5$ map to $6,3$, respectively. We recover $\lambda=\xi+2\eta$.
\end{example}

\section{The odd orthogonal case}\label{sec:b}
Put $\sigma=\tfrac12(1,\ldots,1)$, the spin weight in type $B_n$.
As before, take the Levi $\lev=\mathfrak{gl}_n$ of the roots
$e_i-e_j$. Here $W(\sigma)$ is the one-dimensional Lie algebra
module on which a matrix acts by half its trace. Its tensor square
is the differential of the determinant character. We do not require
$W(\sigma)$ itself to descend to an algebraic $\GL_n$-module.

\begin{lemma}[A vertical strip from the spin weight]\label{lem:strip}
Suppose $\nu,\xi$ are partitions of length at most $n$ with
$c_{\nu,\nu}^{\xi}>0$. For $v\in\{0,1\}^n$ such that $\xi+v$ is
a partition, we have
\[
 c_{B_n}(\nu+\sigma,\nu+\sigma;\xi+v)>0 .
\]
\end{lemma}
\begin{proof}
The weight $\sigma$ vanishes on the simple coroots of the Levi.
Let $j=\sum_i v_i$. Changing signs in the final $n-j$ positions
of a second spin weight gives $\sigma+w\sigma=\col_j$.
Thus $V(\col_j)\subset V(\sigma)^{\otimes2}$ by the extremal
component argument of Section~\ref{sec:cd}. On the Levi,
$W(\col_j)$ is the $j$th exterior power of the defining module.
The vertical Pieri rule gives
$W(\xi+v)\subset W(\xi)\otimes W(\col_j)$.
Together with $W(\xi)\subset W(\nu)^{\otimes2}$ these are precisely
the three inclusions of Lemma~\ref{lem:lift} for
$a=b=\nu$, $s=t=\sigma$, $\zeta=\xi$, $\theta=\col_j$,
$z=\xi+v$. The endpoint cases $j=0,n$ give the trivial and
determinant modules on the Levi.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} in type $B_n$]
Here $\rho=\delta_{n-1}+\sigma$ and the simple roots are
$e_i-e_{i+1}$ for $i<n$ and $e_n$. The order hypothesis forces
integral coordinates. The simple-root coefficients are exactly
the prefix differences, so the allowed targets are the partitions
with
\[
 S_i(\lambda):=\sum_{j=1}^i\lambda_j\le R_i:=i(2n-i)
 \qquad (0\le i\le n).
\]
Let $\ell$ be the number of positive parts. We choose a zero-one
vector $v$ so that $y=\lambda-v$ is a partition of even size
satisfying \eqref{eq:bound} with $m=n-1$, namely $S_i(y)\le R_i-i$.

If $|\lambda|\equiv\ell\pmod2$, take $v=\col_\ell$. This includes
$\lambda=0$. Otherwise $\ell>0$. Let $t$ be the first row of
the last constant run of positive parts, so
$\lambda_t=\cdots=\lambda_\ell>0$ and either $t=1$ or
$\lambda_{t-1}>\lambda_t$. Set $v=\col_\ell-e_t$. The strict drop
when $t>1$ ensures $\lambda_{t-1}-1\ge\lambda_t$, so omitting
the box in row $t$ leaves a partition. In either case $y$ has
even size.

For $i\le\ell$ the desired bound follows immediately by subtracting
$i$ unless a box is omitted and $i\ge t$. In that case
$R_\ell-S_\ell(\lambda)$ is an odd nonnegative integer and is
therefore positive. On $[t-1,\ell]$, $S_i(\lambda)$ agrees with
an affine function of $i$, so $R_i-S_i(\lambda)$ is concave.
It is nonnegative at $t-1$ and positive at $\ell$, hence is at
least one at every integer $t\le i\le\ell$. This accounts for
the omitted box. For $i>\ell$ the prefix sum of $y$ is constant,
while $R_i-i$ is nondecreasing, with successive increment $2(n-i)$
from $i-1$ to $i$.

Apply Proposition~\ref{prop:staircase} to $y$ to obtain
$\nu,\eta,\xi=y-2\eta$ with $c_{\nu,\nu}^{\xi}>0$.
We verify that $\xi+v$ is still a partition. The only possible
ascent of $v$ occurs from $t$ to $t+1$ when a box is omitted
and $t<\ell$. There $y_t-y_{t+1}=1$, so
\[
  \xi_t-\xi_{t+1}=1-2(\eta_t-\eta_{t+1})
\]
is nonnegative and odd, hence at least one.
Apply Lemma~\ref{lem:strip} to $\xi+v$.
Each unused height gives $2\col_{h_k}$ as in Lemma~\ref{lem:columns},
since every sign change is allowed in type $B$. Adding the positive
triples gives the two inputs $\delta_{n-1}+\sigma$ and the output
$\xi+v+2\eta=\lambda$.
\end{proof}

\begin{example}\label{ex:spin}
In $B_3$ take $\lambda=(4,2,2)$. Its size is eight and $\ell=3$.
Omitting row $t=2$ gives $v=(1,0,1)$ and $y=(3,2,1)$.
Take $\nu=(2,1,0)$, $\xi=y$ and $\eta=0$.
Lemma~\ref{lem:flat} gives the required general linear constituent,
and the rise of $v$ at row two cancels the drop of $\xi$ there.
\end{example}

\section{Exceptional root systems}\label{sec:exc}
For $G_2,F_4,E_6,E_7,E_8$ the problem is finite. Prior calculations
are reported in \cite[Remark~7]{CKM}, with the last three attributed
there to Papi. We supply the recurrence, two ways to enumerate its
domain, and the data of a separate exhaustive calculation. Implementation
details are given in Appendix~\ref{sec:reproduction}.

\subsection{An alternating coefficient table}
As in Section~\ref{sec:cd}, let $A_\gamma=\sum_{w\in\mathcal W}\det(w)e^{w\gamma}$.
The Weyl character and denominator formulas give
\begin{equation}\label{eq:den}
 F=A_\rho\,(\ch V(\rho))^2
  =\frac{A_{2\rho}^2}{A_\rho}
  =e^{3\rho}\prod_{\beta\in\Phi^+}
             \frac{(1-e^{-2\beta})^2}{1-e^{-\beta}} .
\end{equation}
Write $f(x)=[e^x]F$. Then $f(wx)=\det(w)f(x)$ and $f(x)=0$ for
$x\notin3\rho-\Qp$. Moreover
\[
 F=\sum_{\lambda\ \mathrm{dominant}}
       c_X(\rho,\rho;\lambda) A_{\lambda+\rho}.
\]
Thus at the strictly dominant point $x=\lambda+\rho$ we have
$f(x)=c_X(\rho,\rho;\lambda)$. This uses only uniqueness of the
strictly dominant weight in a regular orbit.

Put $3\rho-x=\sum_i d_i\alpha_i$, $\beta=\sum_i b_i(\beta)\alpha_i$
and $h(d)=\sum_i d_i$. Write $kb(\beta)\le d$ for the componentwise
comparison. For $d\in\Z_{\ge0}^n$ we have $f(3\rho)=1$ and
\begin{equation}\label{eq:recur}
 d_i f(x)=\sum_{\beta\in\Phi^+}b_i(\beta)
 \sum_{\substack{k\ge1\\kb(\beta)\le d}}
 \epsilon_k f(x+k\beta),\qquad
 \epsilon_k=\begin{cases}1&k\ \text{odd},\\-3&k\ \text{even}.\end{cases}
\end{equation}
To prove this, set $t_i=e^{-\alpha_i}$ and take the logarithmic
derivative $t_i\partial/\partial t_i$ of $e^{-3\rho}F$, a formal
power series with constant term one. For $u=e^{-\beta}$ the
contribution of a factor, divided by $b_i(\beta)$ when it is nonzero,
is
\[
 u\frac{d}{du}\log\frac{(1-u^2)^2}{1-u}
   =\frac{u}{1-u}-\frac{4u^2}{1-u^2}
   =\sum_{k\ge1}\epsilon_k u^k .
\]
Multiplying back by the series and comparing coefficients proves
\eqref{eq:recur}. A second version, obtained by summing over $i$,
replaces $d_i$ by $h(d)$ and $b_i(\beta)$ by $\htn(\beta)=\sum_j b_j(\beta)$.

\runin{Why the recursion is triangular}
Store only strictly dominant $x=\lambda+\rho$ with $d\ge0$ integral,
in order of increasing $h(d)$. If $d\ne0$ one can divide by a
positive $d_i$, or by $h(d)$ in the summed version.
For a term $y=x+k\beta$, its initial deficit vector is $d-kb(\beta)$.
A zero Dynkin label makes $f(y)=0$. If a label
$q=\langle y,\alpha_j^\vee\rangle$ is negative, replace $y$ by
$y-q\alpha_j$ and reverse the sign of the contribution. This
\emph{adds} $q<0$ to coordinate $j$ of the deficit, strictly
decreasing its height. We may discard the term if any deficit becomes
negative, since no later step increases any deficit coordinate.
Alternatively we may finish the reflections first. The orbit is
finite and the height strictly decreases at each reflection, so
this procedure also terminates. A strictly dominant result in the
support range has smaller height than the original $x$.
It therefore has a stored coefficient. This proves by induction
that the computed entries are the exact multiplicities, including
any zeros that might occur.

\subsection{Two exhaustive enumerations}
Use the Cartan matrix $A_{ij}=\langle\alpha_j,\alpha_i^\vee\rangle$.
Thus the $j$th column gives the Dynkin labels of $\alpha_j$.
Positive roots are generated from the simple roots by simple
reflections. To check completeness, any nonsimple positive root
$\beta$ has $(\beta,\alpha_i)>0$ for some $i$, by expanding
$(\beta,\beta)$. Its reflection at $i$ is still positive and has
smaller height. Reversing such steps generates every positive root.

\runin{Enumeration by Dynkin labels}
For $a$ the nonnegative Dynkin labels of $\lambda$, the test is
\[
 d=A^{-1}(2\one-a)\in\Z_{\ge0}^n.
\]
Write $D=\det A$ and $H=\operatorname{adj}(A)$. The first algorithm
checks $D>0$, $AH=DI$ and positivity of all entries of $H$.
Starting with $2H\one$, subtract $a_j$ times the $j$th column of
$H$ successively for $j=1,\ldots,n$. Try every nonnegative
integer $a_j$ leaving all coordinates nonnegative. No later step
can restore a negative coordinate, and the number of choices is
finite. At the end require divisibility by $D$ in every coordinate.
This enumerates each eligible $\lambda$ exactly once.

\runin{Enumeration by subtracting roots}
The second algorithm starts at $2\rho$ and subtracts every positive
root that leaves a dominant weight. Process each new weight once.
The search is finite. Indeed a dominant weight $\lambda$ in the root
lattice has nonnegative simple-root coordinates. To see this, average
the differences $\lambda-w\lambda\in\Qp$ over the Weyl group.
The average of $w\lambda$ is zero. Hence each deficit is bounded by
the corresponding coordinate of $2\rho$.

For completeness, suppose $\mu,\gamma$ are dominant with
$0\ne\gamma-\mu\in\Qp$. Choose any simple root $\beta$
in the support of $\gamma-\mu$. Maintain $\gamma-\mu-\beta\in\Qp$.
If $\mu+\beta$ is not dominant, choose $i$ with
$\langle\mu+\beta,\alpha_i^\vee\rangle<0$. Then
$\langle\beta,\alpha_i^\vee\rangle<0$, so $\beta+\alpha_i$ is a
root by the root-string property. Also
$\langle\gamma-\mu-\beta,\alpha_i^\vee\rangle>0$. Since the
off-diagonal Cartan entries are nonpositive, the coefficient of
$\alpha_i$ in $\gamma-\mu-\beta$ is at least one. We can therefore
replace $\beta$ by $\beta+\alpha_i$. The height of
$\gamma-\mu-\beta$ drops, so eventually $\mu+\beta$ is dominant.
Iterating from this new weight reaches $\gamma$ in finitely many
positive-root additions. Reversing the chain for $\gamma=2\rho$
proves that the second search visits every eligible $\mu$.

\subsection{Results and consistency checks}
The first algorithm uses \eqref{eq:recur} at a smallest positive
$d_i$. The second uses the summed version at every nonzero $d$.
Both test divisibility before division and positivity of the
result. After reconciling the numbering in type $F_4$, the two
lists of Dynkin labels and their multiplicities agreed entry by
entry, without duplicates or unmatched entries.

\begin{table}[ht]
\centering\small
\caption{Multiplicities at all admissible exceptional weights.}\label{tab:exceptional}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Type & $|\Phi^+|$ & Targets & $f=0$ & $f=1$ & Maximum $f$\\
\midrule
$G_2$ & 6   & 14      & 0 & 6   & 3\\
$F_4$ & 24  & 451     & 0 & 20  & 2,874\\
$E_6$ & 36  & 4,679   & 0 & 64  & 420,516\\
$E_7$ & 63  & 54,573  & 0 & 128 & 48,212,155,342\\
$E_8$ & 120 & 950,077 & 0 & 256 & 8,298,608,083,615,848,937,860\\
\bottomrule
\end{tabular}
\end{table}

In addition to checking $\sum_\lambda f(\lambda+\rho)\dim V(\lambda)
=2^{2|\Phi^+|}$ by the Weyl dimension formula, we checked the following
specialization at $q=2$, with $x=\lambda+\rho$ and $d$ its deficit.
\begin{equation}\label{eq:principal}
 \sum_{\lambda} f(x)\,q^{h(d)}
 \prod_{\beta>0}\bigl(q^{\langle x,\beta^\vee\rangle}-1\bigr)
 =
 \prod_{\beta>0}(q^{\htn(\beta)}-1)(q^{\htn(\beta)}+1)^2.
\end{equation}
Indeed, set $e^{-\alpha_i}=q$ in $e^{-3\rho}F$.
For the summand $A_x$ factor out $e^x$. The specialization of
$e^{-x}A_x$ equals $\prod_{\beta>0}(1-q^{\langle x,\beta^\vee\rangle})$
by the denominator identity for the dual root system. Explicitly,
for the half-sum $\rho^\vee$ of positive coroots,
\[
 \langle x-wx,\rho^\vee\rangle
   =\langle x,\rho^\vee-w^{-1}\rho^\vee\rangle .
\]
Using \eqref{eq:den} on the other side and cancelling the common
sign $(-1)^{|\Phi^+|}$ gives \eqref{eq:principal}.

The column headed $f=0$ in Table~\ref{tab:exceptional} records the finite positivity test.
The additional character identities check the computation.
Together with Corollary~\ref{cor:a}, Sections~\ref{sec:cd}
and~\ref{sec:b}, and the reduction to simple factors, this completes
the proof of Theorem~\ref{thm:main}.

\appendix
\section{Reproducing the exceptional calculation}\label{sec:reproduction}

\subsection{Conventions}
Use the Cartan matrix of Section~\ref{sec:exc}. For $E_n$ the
vertices $1,\ldots,n-1$ form a chain and $n$ is attached to $3$.
For $F_4$ use the chain $1,2,3,4$ with the two long roots first, so $A_{32}=-2$,
$A_{23}=-1$. For $G_2$ take $A_{12}=-3$, $A_{21}=-1$.
All other edges are simple. Write $A_{*j}$ for column $j$.
Store each positive root as a pair $(b,r)$, where $b$ is its
simple-root coordinate vector and $r=Ab$.

\subsection{Reference algorithm}
The following pseudocode specifies the calculation of the
multiplicities in Table~\ref{tab:exceptional}. The table $T$ has
keys $x$ in Dynkin labels. The input pairs $(x,d)$ are those of
the first enumeration in Section~\ref{sec:exc}, with $x=a+\one$.
The algorithm uses integer arithmetic throughout.

\begin{center}
\begin{minipage}{.96\linewidth}
\small
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\quad\=\kill
Set $T=\varnothing$. Process $(x,d)$ in increasing order of $h(d)$.\\
\>If $d=0$, set $T[x]=1$ and continue to the next pair.\\
\>Choose $i$ minimizing $d_i$ among the positive entries. Set $s=0$.\\
\>For each $(b,r)$ with $b_i>0$ do\\
\>\>for $k=1,\ldots,\min_{j:\,b_j>0}\lfloor d_j/b_j\rfloor$ do\\
\>\>\>set $y=x+kr$ and $\sigma=1$.\\
\>\>\>While some $y_j<0$ and no entry is zero do\\
\>\>\>\>choose such a $j$ and set $y\gets y-y_jA_{*j}$, $\sigma\gets-\sigma$.\\
\>\>\>If $y$ has no zero entry and $y\in T$, add $\sigma b_i\epsilon_k T[y]$ to $s$.\\
\>Check that $d_i$ divides $s$. Set $T[x]=s/d_i$ and check $T[x]>0$.
\end{tabbing}
\end{minipage}
\end{center}
A missing strictly dominant key contributes zero. Indeed, by
triangularity, every such key in $3\rho-\Qp$ has already been
stored. The value at $x=\one$ must be one since $V(\rho)$ is
self-dual.

The supplementary file \texttt{exceptional.py} implements this
algorithm using only the Python standard library.
From the directory containing the file, run
\texttt{python exceptional.py} with Python 3.10 or later.
The command \texttt{python exceptional.py G2} restricts the run
to $G_2$. The expected output for each type consists of the positive
root count, the number of targets, the number of coefficients equal
to one and the maximum coefficient. A failed divisibility or
positivity test stops the program.

\subsection{Cross-checks}
For a separate calculation we enumerated by subtracting roots and
used the sum of all the coordinate recurrences. In the pseudocode
this amounts to replacing $d_i$ and $b_i$ by $h(d)$ and $h(b)$
and taking all positive roots. For each row we also accumulated the
two character sums of Section~\ref{sec:exc}. This calculation used
checked integer operations in C\# and arbitrary-precision integers
for the character sums. We compared its table with the output of a
JavaScript implementation of the single-coordinate algorithm and
checked the same entries with the Python implementation. The two
algorithms share the character identity \eqref{eq:den}.

The command \texttt{python character\_checks.py} also checks the
domain by subtracting roots and evaluates both character sums on
the Python table. It generates the positive coroots as the positive
roots for the transpose Cartan matrix.

The optional script \texttt{staircase.py} with the flag
\texttt{--examples} traces Examples~\ref{ex:skip}, \ref{ex:c}
and~\ref{ex:spin}. The classical proofs do not use these tests.

\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used to develop and revise the
mathematical arguments, write the verification programs, run the
computations, and draft and edit the manuscript.
The computations in Section~\ref{sec:exc} check the exceptional
cases only.

\end{document}